\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}

\newtheorem{theoremx}{Theorem}
\newenvironment{theorem}[1]{\renewcommand{\thetheoremx}{#1}\begin{theoremx}}{\end{theoremx}}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\QQbar}{\overline{\mathbb{Q}}}
\newcommand{\RR}{\mathbb{R}}

\begin{document}

\title[Minkowski's question mark at Hurwitz continued fractions]{Minkowski's question mark function at
Hurwitz continued fractions: theta-nulls, false theta functions, and $?(e)$}
\author{Shawn Krisman}
\date{December 2026}

\begin{abstract}
By Denjoy's formula, the value of Minkowski's function $?(x)$ at a Hurwitz continued fraction (partial quotients
eventually given by finitely many linear polynomials) is a rational number plus a finite combination of one-sided
theta series at the nome $2^{-A/2}$. We classify which of these combinations are theta-nulls (modular) and which
contain a false theta function. In the modular cases Nesterenko's theorem gives transcendence and algebraic
independence; for instance $?(\tanh 1)=1-\theta_4(\tfrac12)$, $?(\tan 1)=2^{1/4}\theta_2(\tfrac12)-1$, and these two
numbers are algebraically independent. The value $?(e)=12-12\sum_{n\ge0}(-1)^n2^{-n(n+1)}$ is a pure false theta
value, i.e.\ a value of Tschakaloff's function $T_q(z)=\sum z^nq^{-n(n-1)/2}$ at the point where the theta completion
vanishes. Using results of Tschakaloff, Bundschuh, Zudilin, Krattenthaler--Rochev--V\"a\"an\"anen--Zudilin and
V\"a\"an\"anen--Zudilin we show that $?(e)$ is not a quadratic irrationality (whereas $?$ maps every quadratic
irrationality to a rational number), that its irrationality exponent is at most $(3+\sqrt5)/2$, and that $1$, $?(e)$,
$?(\tanh1)$, $?(\tan 1)$ are linearly independent over $\QQ$, as are $1,?(e),?(e^{1/2}),?(e^{1/3}),?(e^{1/5})$.
\end{abstract}

\maketitle

\section{Introduction}

Minkowski's question mark function $?:[0,1]\to[0,1]$ is the increasing homeomorphism sending the Farey mediant
of two neighbours to the arithmetic mean of their images. We extend it to $\RR$ by
\[ ?(x+1)=?(x)+1 \]
(some authors use $x\mapsto ?(x/(1+x))$ instead; the two conventions differ by a rational affine map on each interval
$[n,n+1]$, which affects none of the statements below). Denjoy~\cite{Denjoy1938} and Salem~\cite{Salem1943} gave
the formula
\begin{equation}\label{eq:denjoy}
?([a_0;a_1,a_2,\dots]) \;=\; a_0+2\sum_{k\ge1}(-1)^{k+1}2^{-s_k},\qquad s_k=a_1+\dots+a_k,
\end{equation}
for $a_0\in\ZZ$ and $a_k\ge1$ $(k\ge1)$. Since an eventually periodic continued fraction makes~\eqref{eq:denjoy} a
geometric series, $?$ maps quadratic irrationalities to rational numbers, e.g.\ $?(\sqrt2)=7/5$, and conversely
$?(x)\notin\QQ$ for every other irrational $x$. Transcendental values of $?$ at points built for the purpose are
easy to produce: if the partial sums are $s_k=k!$ (that is, $a_k=k!-(k-1)!$), then~\eqref{eq:denjoy} makes
$?(x)=2\sum_{k\ge1}(-1)^{k+1}2^{-k!}$ a Liouville number. At classical constants, however, essentially nothing more seems
to be known about $?(x)$; in particular we found no proof in the
literature that $?$ takes a transcendental value at any classical constant such as $e$, $\tanh 1$ or $\tan 1$ (cf.\ the
problem list~\cite{Alkauskas2016}; Defant and Lee~\cite[Conj.~7.17]{DefantLee2025} conjecture the transcendence of a
preimage under the related interrobang function, namely of $\text{\textinterrobang}^{-1}(1/8)$).

A \emph{Hurwitz continued fraction} is one of the form
\begin{equation}\label{eq:hurwitz}
x=[a_0;b_1,\dots,b_r,\overline{\alpha_1 j+\beta_1,\dots,\alpha_p j+\beta_p}]_{j\ge0},
\end{equation}
with integers $\alpha_i\ge0$, $\beta_i$ and all displayed partial quotients $\ge1$. We write
\[ A=\alpha_1+\dots+\alpha_p,\qquad \varepsilon=(-1)^p,\qquad Q=2^{-A/2}. \]
The classical examples (Euler, Lambert, Hurwitz; see Perron~\cite{Perron}) are collected in Table~\ref{tab:hurwitz}.
For $A\ge1$ the exponents $s_k$ in~\eqref{eq:denjoy} grow quadratically along each residue class modulo $p$, so
$?(x)$ is a finite combination of one-sided theta series in the nome $Q$. Our first observation is that the
classical cases split cleanly.

\begin{theorem}{A}\label{thm:A}
Let $x=[a_0;a,a+d,a+2d,\dots]$ with $a,d\ge1$ and $2a/d=2k+1$ an odd integer (equivalently
$x-a_0=I_\nu(2/d)/I_{\nu-1}(2/d)$ with $\nu=k+\tfrac12$). Then $d$ is even, $q:=2^{-d/2}\in\QQ$, and
\[ ?(x)=a_0+2(-1)^{k+1}q^{-k^2}\Bigl[\tfrac12\bigl(\theta_4(q)-1\bigr)-\sum_{j=1}^{k}(-1)^jq^{j^2}\Bigr]. \]
In particular $?(x)=\gamma+w\,\theta_4(q)$ with $\gamma,w\in\QQ$, $w\neq0$, so $?(x)$ is transcendental. For example
\[ ?(\tanh\tfrac1n)=1-\theta_4(2^{-n}),\quad ?(\coth 1)=1+2\theta_4(\tfrac12),\quad
?(\coth\tfrac12)=4\theta_4(\tfrac14),\quad ?(\coth\tfrac13)=8\theta_4(\tfrac18)-3. \]
Moreover $?(\tan 1)=2^{1/4}\theta_2(\tfrac12)-1$ and $?(\cot 1)=2-2^{-3/4}\theta_2(\tfrac12)$ are transcendental.
\end{theorem}

Here $\theta_2(q)=\sum_{n\in\ZZ}q^{(n+1/2)^2}$, $\theta_3(q)=\sum_{n\in\ZZ}q^{n^2}$, $\theta_4(q)=\sum_{n\in\ZZ}(-1)^nq^{n^2}$.

\begin{corollary}\label{cor:C}
\textup{(C1)} $?(\tanh 1)$ and $?(\tan 1)$ are algebraically independent over $\QQ$.
\textup{(C2)} $?(\tanh 1)$ and $?(\tanh\tfrac12)$ are algebraically independent over $\QQ$.
\end{corollary}

Theorem~\ref{thm:B} (Section~\ref{sec:B}) describes the general Hurwitz case. The values not covered by it are
those whose decomposition contains a \emph{false} theta function; the most prominent is
\begin{equation}\label{eq:qe}
?(e)=12-12F,\qquad F=\sum_{n\ge0}(-1)^n2^{-n(n+1)},
\end{equation}
where $F$ is Rogers' false theta function~\cite{Rogers1917} at $q=\tfrac14$; its bilateral completion
$\sum_{n\in\ZZ}(-1)^n2^{-n(n+1)}$ vanishes identically, so no modular form is available. In Tschakaloff's normalisation
$T_q(z)=\sum_{n\ge0}z^nq^{-n(n-1)/2}$ one has $F=1-T_4(-1)$. Section~\ref{sec:e} uses the arithmetic theory of
$T_q$ developed since Tschakaloff~\cite{Tschakaloff1919,Tschakaloff1921} to prove:

\begin{theorem}{C}\label{thm:C}
\textup{(i)} $?(e)$ lies in no quadratic field; the same holds for $?(e^{1/n})$, $?(\tan\frac1n)$, $?(\cot\frac1n)$
$(n\ge2)$ and for $?(I_k(2/d)/I_{k-1}(2/d))$ $(k,d\ge1)$.
\textup{(ii)} Each of these numbers $\xi$ has irrationality exponent $\mu(\xi)\le(3+\sqrt5)/2$.
\textup{(iii)} The numbers $1,?(e),?(\tanh1),?(\tan1)$ are linearly independent over $\QQ$.
\textup{(iv)} The numbers $1,?(e),?(e^{1/2}),?(e^{1/3}),?(e^{1/5}),?(e^{1/6}),?(e^{1/7}),\dots$ ($e^{1/n}$, $n$
squarefree) are linearly independent over $\QQ$.
\end{theorem}

Part~(i) is a statement about $e$ itself: $e$ is not the preimage under $?$ of any quadratic irrationality. We also
note the identity $?(e)=6\,?(I_1(1)/I_0(1))=6\,?([0;2,4,6,\dots])$ (Proposition~\ref{prop:tsch}).
The transcendence of $?(e)$ remains open; it is equivalent to the transcendence of a false theta value, a problem
that Mahler expected to stay open for a long time (quoted in~\cite[\S4]{BundschuhSurvey}).

\smallskip
\noindent\emph{Novelty.} The transcendence inputs (Nesterenko's theorem and its consequences for theta-nulls,
Tschakaloff-type results) are classical. What we have not found in the literature is the bridge from $?$ at Hurwitz
continued fractions to theta and Tschakaloff values, and with it any proved transcendental value of~$?$ at a
classical constant (as opposed to points such as the Liouville-type example above, whose partial quotients are
chosen through~\eqref{eq:denjoy} for the purpose). The bridge is a short computation from~\eqref{eq:denjoy}, so we present it as a note.

\section{Hurwitz continued fractions and Denjoy's formula}

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lllc@{}}
\toprule
$x$ & continued fraction & $?(x)$ & status\\
\midrule
$\tanh\frac1n$ & $[0;\overline{(2j+1)n}]$ & $1-\theta_4(2^{-n})$ & transc.\\
$\coth\frac1n$ & $[n;\overline{(2j+3)n}]$ & $n+2+2^n(\theta_4(2^{-n})-1)$ & transc.\\
$\tan 1$ & $[1;1,\overline{1,2j+3}]$ & $2^{1/4}\theta_2(\frac12)-1$ & transc.\\
$\cot 1$ & $[0;1,1,\overline{1,2j+3}]$ & $2-2^{-3/4}\theta_2(\frac12)$ & transc.\\
$\tan\frac1n$, $n\ge2$ & $[0;n-1,\overline{1,(2j+3)n-2}]$ & $\sum_{m\ge1}2^{m-nm^2}$ & not quadr.\\
$\cot\frac1n$, $n\ge2$ & $[n-1;\overline{1,(2j+3)n-2}]$ & $n+1-2^{n-1}\,?(\tan\frac1n)$ & not quadr.\\
$e$ & $[2;\overline{1,2j+2,1}]$ & $12-12\sum_{m\ge0}(-1)^m2^{-m(m+1)}$ & not quadr.\\
$e^{1/n}$, $n\ge2$ & $[1;\overline{(2j+1)n-1,1,1}]$ & $7-6\sum_{m\ge0}(-1)^m2^{-nm^2-m}$ & not quadr.\\
$\frac{I_k(2/d)}{I_{k-1}(2/d)}$, $k\in\ZZ_{\ge1}$ & $[0;\overline{(k+j)d}]$ & $2-2\sum_{m\ge0}(-1)^m2^{-dkm-dm(m-1)/2}$ & not quadr.\\
$e^2$ & $[7;\overline{3j+2,1,1,3j+3,12j+18}]$ & three Tschakaloff values at $q=2^{18}$ & irrational$^\dagger$\\
quadratic & eventually periodic & rational & ---\\
\bottomrule
\end{tabular}
\medskip
\caption{Classical Hurwitz continued fractions (Euler, Lambert, Hurwitz; see~\cite{Perron}) and the corresponding
values of $?$. ``Not quadr.'' refers to Theorem~\ref{thm:C}. The general $e^{2/m}$ ($m$ odd) behaves like $e^2$.
${}^\dagger$Trivial: $?(x)\notin\QQ$ for every irrational $x$ that is not quadratic.}
\label{tab:hurwitz}
\end{table}

The expansions in Table~\ref{tab:hurwitz} are classical theorems: those of $e$ and $e^{1/n}$ go back to
Euler~\cite{Euler1744}; $\tanh\frac1n$ and $\tan\frac1n$ go back to Lambert~\cite{Lambert1768}; the ratio
$I_\nu(z)/I_{\nu-1}(z)=1/(2\nu/z+1/(2(\nu+1)/z+\cdots))$ follows from the recurrence
$I_{\nu-1}(z)-I_{\nu+1}(z)=(2\nu/z)I_\nu(z)$ (Gauss); $e^2$ and $e^{2/m}$ are due to Hurwitz~\cite{Hurwitz1891}. All are
in Perron~\cite{Perron}. (They were also checked on the first $60$ partial quotients computed from the numbers.)

Let $x$ be as in~\eqref{eq:hurwitz} with $A\ge1$. Put $s=s_r$, $B=\beta_1+\dots+\beta_p$,
$a_i=\alpha_1+\dots+\alpha_i$ and $b_i=\beta_1+\dots+\beta_i$. For $k=r+pj+i$ $(1\le i\le p$, $j\ge0)$,
\begin{equation}\label{eq:sk}
s_k = s + A\tbinom j2 + Bj + a_ij + b_i = \tfrac A2 (j+u_i)^2+\kappa_i,\qquad u_i=\frac{B+a_i}{A}-\frac12,
\end{equation}
with $\kappa_i\in\QQ$, and $(-1)^{k+1}=(-1)^{r+i+1}\varepsilon^j$. Hence
\begin{equation}\label{eq:decomp}
?(x)=\gamma_0+\sum_{i=1}^pC_i\,T_{u_i}(Q),\qquad T_u(Q):=\sum_{j\ge0}\varepsilon^jQ^{(j+u)^2},
\end{equation}
where $\gamma_0=a_0+2\sum_{k\le r}(-1)^{k+1}2^{-s_k}\in\QQ$ and $C_i=2(-1)^{r+i+1}2^{-\kappa_i}\in\QQbar^\times$.
Since $T_{u+1}=\varepsilon(T_u-Q^{u^2})$, every $T_{u_i}$ can be rewritten through $T_v$, $v\equiv u_i\pmod 1$,
$v\in[0,1)$, at the cost of an algebraic constant. Collecting terms we get
$?(x)=\gamma+\sum_{v}W_vT_v(Q)$ with $\gamma,W_v\in\QQbar$, the sum running over the \emph{classes} $v\in[0,1)$
that occur. Each class that occurs has $W_v\neq0$: $W_v$ is a signed sum of the numbers $2\cdot2^{-\kappa_i}$
over the $i$ in that class, and these $\kappa_i$ are pairwise distinct (otherwise two different $s_k$ would coincide)
and differ by integers, so the largest term dominates.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Here $p=1$, $s_m=am+d\binom m2=\frac d2\bigl((m+k)^2-k^2\bigr)$ because $2a/d-1=2k$. Since $2a/d$ is an odd
integer, the $2$-adic valuations of $2a$ and $d$ agree, so $d$ is even and $q=2^{-d/2}$ is rational. With $n=m+k$,
\[ ?(x)-a_0=2\sum_{m\ge1}(-1)^{m+1}q^{(m+k)^2-k^2}=2(-1)^{k+1}q^{-k^2}\sum_{n\ge k+1}(-1)^nq^{n^2}, \]
and $\sum_{n\ge1}(-1)^nq^{n^2}=\frac12(\theta_4(q)-1)$. The examples are $k=0$ ($\tanh\frac1n$: $a=n$, $d=2n$) and $k=1$
($\coth\frac1n$: $a=3n$, $d=2n$). For $\tan1=[1;1,1,3,1,5,\dots]$ one finds $s_{2j}=j^2+j$ and
$s_{2j+1}=m^2+m-1$ with $m=j+1$, so with $S=\sum_{m\ge1}2^{-m(m+1)}$ we get $?(\tan1)=1+2(2S-S)=1+2S$, and
$1+S=2^{-3/4}\theta_2(\frac12)$ because $\theta_2(q)=2q^{1/4}\sum_{n\ge0}q^{n(n+1)}$. For
$\cot1=[0;1,1,1,3,\dots]$ the partial sums are shifted by one and $?(\cot1)=1-\frac12(?(\tan1)-1)$.
Transcendence of $\theta_4(q)$ and $\theta_2(q)$ at algebraic $q\in(0,1)$ is due to Bertrand~\cite{Bertrand1997} and
Duverney--Nishioka--Nishioka--Shiokawa~\cite{DNNS1996}, as a consequence of Nesterenko's theorem~\cite{Nesterenko1996};
it also follows from Lemma~\ref{lem:theta}.
\end{proof}

\section{Theta-nulls and algebraic independence}

\begin{lemma}\label{lem:theta}
Let $q\in(0,1)$ be algebraic. Then any two of $\theta_2(q),\theta_3(q),\theta_4(q)$ are algebraically independent over
$\QQ$.
\end{lemma}

This is stated in~\cite{Bertrand1997,DNNS1996} (see also~\cite[Lemma~4]{ElsnerShiokawa2012}); we recall the argument.

\begin{proof}
Nesterenko~\cite{Nesterenko1996} proved that for $0<|\mathfrak q|<1$ the field
$\QQ(\mathfrak q,P(\mathfrak q),Q(\mathfrak q),R(\mathfrak q))$ has transcendence degree $\ge3$, where
$Q=E_4=1+240\sum\sigma_3(n)\mathfrak q^n$ and $R=E_6=1-504\sum\sigma_5(n)\mathfrak q^n$. For algebraic
$\mathfrak q=q^2$ this gives that $E_4(q^2)$ and $E_6(q^2)$ are algebraically independent. The classical identities
\[ E_4(q^2)=\tfrac12(\theta_2^8+\theta_3^8+\theta_4^8),\qquad
E_6(q^2)=\tfrac12(\theta_2^4+\theta_3^4)(\theta_3^4+\theta_4^4)(\theta_4^4-\theta_2^4),\qquad
\theta_3^4=\theta_2^4+\theta_4^4, \]
all at the nome $q$, show $E_4(q^2),E_6(q^2)\in\QQ[\theta_2^4,\theta_4^4]$. Hence $\theta_2(q)^4,\theta_4(q)^4$ are
algebraically independent, and by Jacobi's identity so is every pair.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
(C1) Both values live at the nome $\frac12$: $?(\tanh1)=1-\theta_4(\frac12)$ and $?(\tan1)=2^{1/4}\theta_2(\frac12)-1$.
Apply Lemma~\ref{lem:theta}. (C2) $?(\tanh\frac12)=1-\theta_4(\frac14)$, and Gauss's identity
$\theta_4(q^2)^2=\theta_3(q)\theta_4(q)$ gives $\theta_3(\frac12)^2=\theta_4(\frac14)^4/\theta_4(\frac12)^2$. So
$\QQ(\theta_4(\frac12),\theta_4(\frac14))$ and $\QQ(\theta_3(\frac12),\theta_4(\frac12))$ have the same algebraic
closure, of transcendence degree $2$ by Lemma~\ref{lem:theta}.
\end{proof}

\begin{remark}
(C2) is the case $n=2$, $q=\frac12$ of Elsner--Tachiya~\cite[Thm.~1.3]{ElsnerTachiya2016}, who prove the algebraic
independence of $\theta_4(n\tau)$ and $\theta_4(\tau)$ for $n\in\{2,4,6,8,10\}$ at algebraic $e^{\pi i\tau}$; see
also Elsner~\cite{Elsner2015} for $\theta_3$. All modular values at the nome $\frac12$ (from $\tanh 1$, $\coth1$,
$\tan1$, $\cot1$) generate a field of transcendence degree $2$; e.g.\ $2\,?(\tanh1)+?(\coth1)=3$.
\end{remark}

\section{The general Hurwitz case}\label{sec:B}

Fix $x$ as in~\eqref{eq:hurwitz} with $A\ge1$ and the decomposition $?(x)=\gamma+\sum_vW_vT_v(Q)$. For $v\in(0,1)$,
substituting $j\mapsto-1-j$ shows
\begin{equation}\label{eq:pair}
\Theta_v:=T_v+\varepsilon T_{1-v}=\sum_{n\in\ZZ}\varepsilon^nQ^{(n+v)^2},
\end{equation}
a theta-null with rational characteristic (a modular form of weight $\frac12$), while $\Phi_v:=T_v-\varepsilon T_{1-v}$
is a false theta function. The classes behave as follows.

\begin{itemize}
\item \emph{Class $0$} is always modular: $T_0=\frac12(1+\theta_3(Q))$ if $\varepsilon=1$ and
$\frac12(1+\theta_4(Q))$ if $\varepsilon=-1$.
\item \emph{Class $\frac12$} is modular if $\varepsilon=1$, with $T_{1/2}=\frac12\theta_2(Q)$. If $\varepsilon=-1$ the
completion~\eqref{eq:pair} vanishes identically (it is $\theta_1(0)$), and
$T_{1/2}=Q^{1/4}\sum_{j\ge0}(-1)^jQ^{j(j+1)}$ is a pure false theta value.
\item \emph{A pair of classes} $\{v,1-v\}$ with $v\notin\{0,\frac12\}$ contributes
$W_vT_v+W_{1-v}T_{1-v}=M_v\Theta_v+D_v\Phi_v$ with $M_v=\frac12(W_v+\varepsilon W_{1-v})$ and
$D_v=\frac12(W_v-\varepsilon W_{1-v})$. It is modular if and only if $W_{1-v}=\varepsilon W_v$ (a missing class has
weight $0$).
\end{itemize}

\begin{theorem}{B}\label{thm:B}
Call $x$ \emph{modular} if class $\frac12$ is absent when $\varepsilon=-1$ and $W_{1-v}=\varepsilon W_v$ for every
$v\notin\{0,\frac12\}$. Then $?(x)$ is $\gamma$ plus a $\QQbar$-linear combination of $\theta_3(Q)$ or $\theta_4(Q)$,
$\theta_2(Q)$ and the $\Theta_v(Q)$. If all classes lie in $\{0,\frac12\}$, $x$ is modular, and $A\ge1$, then $?(x)$
is transcendental.
\end{theorem}

\begin{proof}
The first assertion is the case analysis above. If only classes $0$ and $\frac12$ occur, then
$?(x)=\gamma+a\,\theta_{3\text{ or }4}(Q)+b\,\theta_2(Q)$ with $\gamma,a,b\in\QQbar$, and $b=0$ unless $\varepsilon=1$
(then the first theta is $\theta_3$). Since $A\ge1$, some class occurs, so $(a,b)\ne(0,0)$ by $W_v\ne0$; Lemma~\ref{lem:theta} at the algebraic
nome $Q\in(0,1)$ shows $?(x)\notin\QQbar$.
\end{proof}

\begin{remark}[general characteristic; proof sketch]
For modular $x$ with classes outside $\{0,\frac12\}$ we expect $?(x)$ to be transcendental whenever it is irrational.
Sketch: $f=\sum_vM_v\Theta_v$ is a modular form of weight $\frac12$ on some $\Gamma(N)$ with algebraic Fourier
coefficients, so $g=f^8/E_4$ is a modular function for $\Gamma(N)$ with cyclotomic-algebraic coefficients and hence
algebraic over $\QQbar(j)$ (Shimura~\cite[Ch.~6]{Shimura1971}). At $\tau_0$ with $e^{\pi i\tau_0}=Q$, $j(\tau_0)$ is
transcendental by Nesterenko. If $f(\tau_0)=0$ then $j(\tau_0)$ would be algebraic; if $f(\tau_0)\in\QQbar^\times$ then
$E_4(\tau_0)$, hence $E_6(\tau_0)$, would be algebraic over $\QQ(j(\tau_0))$, contradicting Nesterenko. We have not
written out the modularity of $\Theta_v$ on an explicit $\Gamma(N)$ with its multiplier, so this case is labelled a
sketch. No entry of Table~\ref{tab:hurwitz} needs it.
\end{remark}

\begin{remark}[controls]
For quadratic irrationalities all $\alpha_i=0$, so $A=0$, $Q=1$, and~\eqref{eq:decomp} degenerates into a geometric
series, as it must. For $e$ one has $p=3$, $\varepsilon=-1$, $A=2$, and by~\eqref{eq:sk} all $u_i\equiv\frac12$, so $e$
lies entirely in the false class $\frac12$: Theorem~\ref{thm:B} says nothing about $?(e)$. Likewise $\tan\frac1n$
($n\ge2$) has a single class $\equiv-\frac1{2n}$ whose partner is missing, so both $M_v$ and $D_v$ are nonzero.
\end{remark}

\section{$?(e)$ and Tschakaloff's function}\label{sec:e}

Let $T_q(z)=\sum_{n\ge0}z^nq^{-n(n-1)/2}$ $(|q|>1)$; it satisfies $T_q(qz)=qz\,T_q(z)+1$. We also write
$T^*_q(z)=T_q(z/q)=\sum_{n\ge0}q^{-n(n+1)/2}z^n$ (the normalisation of~\cite{KRVZ2009,VZ2008}). Along each residue
class the exponent in~\eqref{eq:denjoy} is an integer-valued quadratic $s(j)=A\binom j2+\ell j+c$, so
$\sum_j\varepsilon^j2^{-s(j)}=2^{-c}T_{2^A}(\varepsilon2^{-\ell})$. Thus every Hurwitz value is
\begin{equation}\label{eq:tsch}
?(x)\in\QQ+\sum_{0\le r<A,\ \pm}\QQ\,T_{2^A}(\pm2^{-r}),
\end{equation}
the reduction of the exponent $\ell$ modulo $A$ being done with the functional equation.

\begin{proposition}\label{prop:tsch}
\begin{align*}
?(e)&=12-12\,T^*_4(-1), & ?(e^{1/n})&=7-6\,T^*_{4^n}(-2^{n-1})\ (n\ge2),\\
?(\tan\tfrac1n)&=T^*_{4^n}(2^{n+1})-1\ (n\ge2), & ?(\cot\tfrac1n)&=n+1-2^{n-1}?(\tan\tfrac1n)\ (n\ge2),\\
?\Bigl(\tfrac{I_1(2/d)}{I_0(2/d)}\Bigr)&=2-2\,T^*_{2^d}(-1), & ?\Bigl(\tfrac{I_{k+1}(2/d)}{I_k(2/d)}\Bigr)&\in
\QQ+\QQ^\times T^*_{2^d}(-1)\ (k\ge1).
\end{align*}
In particular $?(e)=6\,?(I_1(1)/I_0(1))$.
\end{proposition}

\begin{proof}
For $e=[2;\overline{1,2j+2,1}]$: $s_{3j+1}=j^2+3j+1$, $s_{3j+2}=j^2+5j+3$, $s_{3j+3}=j^2+5j+4$, and the three classes
telescope to $?(e)=3\sum_{j\ge0}(-1)^j2^{-j^2-3j}=12-12\sum_{n\ge0}(-1)^n2^{-n(n+1)}$. For
$e^{1/n}=[1;\overline{(2j+1)n-1,1,1}]$ the block sums are $S_j=nj^2+j$, giving $s_{3j+1}=n(j+1)^2+j-1$,
$s_{3j+2}=n(j+1)^2+j$, $s_{3j+3}=n(j+1)^2+j+1$ and
$?(e^{1/n})=1+3\sum_{j\ge0}(-1)^j2^{-n(j+1)^2-j}=7-6\sum_{m\ge0}(-1)^m2^{-nm^2-m}$. For
$\tan\frac1n=[0;n-1,\overline{1,(2j+3)n-2}]$: $s_1=n-1$, $s_{2j+2}=n(j+1)^2-j$, $s_{2j+3}=n(j+2)^2-j-2$, and the series
telescopes to $\sum_{m\ge1}2^{m-nm^2}$. For $y=[0;a_1,a_2,\dots]$,~\eqref{eq:denjoy} gives $?(1/y)=a_1+2-2^{a_1}?(y)$,
which yields $\cot\frac1n$. For $[0;kd,(k+1)d,\dots]$ one has $s_m=dkm+d\binom m2$, so
$?(x)=2-2\sum_{m\ge0}(-1)^m2^{-s_m}$; for $k=1$ this is $2-2T^*_{2^d}(-1)$, and the functional equation relates the
other $k$ to $k=1$. Finally $d=2$, $k=1$ gives $2-2T^*_4(-1)=\frac16?(e)$.
\end{proof}

The four classes modulo $4^\ZZ$ at $q=4$ are then: $T_4(1)=1+2^{-3/4}\theta_2(\frac12)$ ($\tan1$),
$T_4(\frac12)=\frac12(1+\theta_3(\frac12))$, $T_4(-\frac12)=\frac12(1+\theta_4(\frac12))$ ($\tanh1$), and the false
point $T_4(-1)$ ($e$). In general $z$ and $1/(q^2z)$ are paired by the bilateral completion
$\sum_{n\in\ZZ}z^nq^{-n(n-1)/2}=T_q(z)+(qz)^{-1}T_q(1/(q^2z))$, which is Section~\ref{sec:B} in other coordinates.

We use the following results.
\begin{itemize}
\item[(T)] \emph{Tschakaloff~\cite[Satz~I]{Tschakaloff1921}.} Let $q\in\ZZ$, $|q|\ge2$, and let
$\alpha_1,\dots,\alpha_m\in\QQ^\times$ with no ratio $\alpha_h/\alpha_k$ $(h\ne k)$ in $q^\ZZ$. Then
$1,T_q(\alpha_1),\dots,T_q(\alpha_m)$ are linearly independent over $\QQ$. (Tschakaloff allows rational $q=s/r$ with
$|s|>|r|^{\sigma_m}$; for integer $q$ the condition is $|q|>1$. See also~\cite{BundschuhShiokawa1984} and
\cite[Thm.~4]{BundschuhSurvey} for a quantitative form.)
\item[(B)] \emph{Zudilin~\cite[Theorem]{Zudilin2007}, a quantitative form of Bundschuh~\cite[Satz~2]{Bundschuh1974}.}
For $q\in\ZZ$, $|q|\ge2$, and $z\in\QQ^\times$: $|T_q(z)-a/b|>|b|^{-(3+\sqrt5)/2-\epsilon}$ for all
$|b|\ge b_0(\epsilon)$. (We checked this against the statement in~\cite{Zudilin2007}, which is for $q=q_1/q_2$ with
$\sigma=\log|q_2|/\log|q_1|<\sigma_0=(3-\sqrt5)/2$ and gives the exponent $1+(\sqrt5-1)/(2(\sigma_0-\sigma))+\epsilon$;
for integer $q$, $\sigma=0$ and this is $(3+\sqrt5)/2$. Bundschuh's paper~\cite{Bundschuh1974} is the original source
of the bound, as attributed in~\cite{Zudilin2007}.)
\item[(K)] \emph{Krattenthaler--Rochev--V\"a\"an\"anen--Zudilin~\cite[Thm.~1]{KRVZ2009}} (case $\lambda=0$). For
$q\in\ZZ$, $|q|\ge2$, and $\alpha$ in a quadratic field $K$, $\alpha\ne0$: $T^*_q(\alpha)\notin K$. (The statement of
\cite[Thm.~1]{KRVZ2009} is for $q=\rho/\sigma$ and assumes $\gamma=\log|\rho|/\log|\sigma|>3.2769\ldots$; for $q\in\ZZ$
we use the convention $\gamma=\infty$, which is stated in the proof of Theorems~1--2, p.~22 of the arXiv version, and
in the abstract.) Earlier, as stated in~\cite[p.~2]{KRVZ2009}, Bézivin~\cite{Bezivin1998} proved non-quadraticity of
$T^*_q(\alpha)$, $\alpha\in\QQ^\times$, for $q=\alpha'/\beta'$ with $\log|\alpha'|/\log|\beta'|>14$.
\item[(VZ)] \emph{V\"a\"an\"anen--Zudilin~\cite[Thm.~1]{VZ2008}.} Let $q\in\ZZ\setminus\{0,\pm1\}$ and
$t_1,\dots,t_d$ positive integers such that $\sqrt{t_i/t_j}\notin\QQ$ for $i\ne j$. Then for all
$\beta_1,\dots,\beta_d\in\QQ^\times$ the numbers $1,T^*_{q^{t_1}}(\beta_1),\dots,T^*_{q^{t_d}}(\beta_d)$ are linearly
independent over $\QQ$.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
(i), (ii): by Proposition~\ref{prop:tsch} each listed value is $r+s\,T^*_q(\alpha)$ with $r,s\in\QQ$, $s\ne0$,
$q=2^A\in\ZZ_{\ge2}$ and $\alpha\in\QQ^\times$; apply (K) and (B), noting that non-quadraticity and the irrationality
exponent are invariant under $\xi\mapsto r+s\xi$. (iii): in the normalisation $T_4$ we have $?(e)=12\,T_4(-1)$, $?(\tanh1)=2-2\,T_4(-\frac12)$ and
$?(\tan1)=2\,T_4(1)-3$; the points $-1,-\frac12,1$ have pairwise ratios in $\{\pm2,\pm\frac12,-1\}$, which avoid
$4^\ZZ$, so (T) applies. (iv): $?(e^{1/n})$ is affine in $T^*_{2^{2n}}(\beta_n)$ with $\beta_n\in\QQ^\times$ (and $?(e)$ in
$T^*_{2^2}(-1)$); take $q=2$, $t=2n$ in (VZ); for squarefree $n_i\ne n_j$ the ratio $n_i/n_j$ is not a square.
\end{proof}

The same argument gives more: $1,?(e),\theta_4(\frac12),\theta_3(\frac12),2^{1/4}\theta_2(\frac12)$ are linearly
independent over $\QQ$; for $n\ge2$ the numbers $1,?(e^{1/n}),?(\tanh\frac1n),?(\tan\frac1n),?(I_1(\frac1n)/I_0(\frac1n))$
are linearly independent (points $-2^{-(n+1)},-2^{-n},2^{-(n-1)},-1$ for $q=4^n$); and in (iv) any family of the
single-term values of Proposition~\ref{prop:tsch} with distinct parameters $q_i=2^{A_i}$ whose exponents $A_i$ have
pairwise non-square ratios may be used (take $q=2$, $t_i=A_i$ in (VZ)). For example, $1,?(e),?(\tan\frac12),
?(I_1(\frac23)/I_0(\frac23))$ are linearly independent over $\QQ$: these values are affine in $T^*_{2^2}(-1)$,
$T^*_{2^4}(8)$ and $T^*_{2^3}(-1)$ (since $I_1(\frac23)/I_0(\frac23)=[0;3,6,9,\dots]$, $d=3$), so $A=2,4,3$, with ratios
$\frac12,\frac23,\frac43$, none of them a square.

\begin{remark}[controls and limits]
(a) The hypotheses of (T) are sharp for our purpose. The functional equation $T_q(qz)=qz\,T_q(z)+1$, applied twice
(at $z=-\frac14$ and $z=-\frac1{16}$), gives $T_4(-1)=1-T_4(-\frac14)=\frac14T_4(-\frac1{16})$. Since
$?(e)=12\,T_4(-1)$ and $?(I_2(1)/I_1(1))=?([0;4,6,8,\dots])=2-2\,T_4(-\frac1{16})$ (here $s_m=m^2+3m$), this says
$?(I_2(1)/I_1(1))=2-\frac23?(e)$, a genuine linear relation between the points $-1$ and $-\frac1{16}$, whose ratio
$16$ lies in $4^\ZZ$.
(b) Hypothesis $\sqrt{t_i/t_j}\notin\QQ$ in (VZ) cannot simply be dropped: the even part of $T_4$ gives
$T_4(1)+T_4(-1)=2T_{256}(\frac14)$, i.e.\ $6\,?(\tan 1)+?(e)+18=24\,T_{256}(\frac14)$. (VZ) has a case for rational
$\sqrt{t_i/t_j}$ too, but it needs $\beta_j^{\sqrt{t_i/t_j}}/\beta_i$ multiplicatively independent of $q$, which fails
for our points $\pm2^k$. This is why $?(e)$ and $?(e^2)$ ($A=2$, $18$) or $?(e)$ and $?(e^{1/4})$ ($A=2$, $8$) are
not covered.
(c) The bilateral sum $\sum_{n\in\ZZ}(-1)^n2^{-n(n+1)}=0$ is rational; in Tschakaloff coordinates it is
$T^*_4(-1)-T^*_4(-1)$, a trivial linear form, so none of (T), (B), (K) applies.
(d) $?(e^2)$ and $?(e^{2/m})$ involve three distinct Tschakaloff points at $q=2^{18}$ (resp.\ $2^{18m}$), so (K)
does not apply. Their irrationality is trivial ($?(x)\notin\QQ$ for every irrational $x$ that is not quadratic, see
Section~1); only a bound for their irrationality exponent needs more, and it follows from the quantitative version of
(T) due to Bundschuh--Shiokawa~\cite{BundschuhShiokawa1984}, which we know only as stated
in~\cite[Thm.~4]{BundschuhSurvey}.
(e) The method of~\cite{KRVZ2009} stops at degree $2$; we do not know whether $?(e)$ is cubic.
\end{remark}

\begin{remark}[numerics]
All identities above were checked to $1200$ digits against~\eqref{eq:denjoy} evaluated on continued fractions computed
from the numbers themselves; $?(e)=2.8154182545813457028\dots$ (OEIS A120026). These checks are not used in the proofs.
\end{remark}

\section{Open problems}

\begin{enumerate}
\item Is $?(e)$ transcendental? Equivalently, is the false theta value $\sum_{n\ge0}(-1)^n2^{-n(n+1)}$ transcendental?
Mahler's method misses $T_q$ barely (the functional equation has $m=r(\Omega)=1$, see~\cite[\S4]{BundschuhSurvey}),
and Nesterenko's theorem needs a modular completion, which is absent here.
\item Is $?(e)$ not cubic (i.e.\ of degree $\ge4$ over $\QQ$, or transcendental)? Is $?(e^2)$ of degree $\ge3$?
\item Are $1,?(e),?(e^2)$ linearly independent over $\QQ$? Are $?(e)$ and $?(\tanh 1)$ algebraically independent?
\item Better irrationality measures: Koizumi--Yokoi~\cite{KoizumiYokoi2026} (an AI-assisted preprint, not yet
refereed) obtain $18/7$ for $\sum_{n\ge0} x^{-n(n+1)/2}$, $x\in\ZZ$, $|x|\ge2$, which gives $\mu(?(\tan1))\le18/7$; nothing comparable is known at the false point
$T^*_4(-1)$.
\end{enumerate}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}